\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathrsfs,amsmath,amssymb,amsthm,mathtools,esint}
\usepackage[letterpaper,textwidth=15.65cm,textheight=23.9cm,
            centering,headsep=17pt]{geometry}
\usepackage{microtype,xcolor,array,booktabs,xurl}
\definecolor{ink}{HTML}{194B65}
\usepackage[unicode,colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Fourier gaps and exact low-degree projections of monotone Boolean functions},pdfauthor={Yibo Peng, Haotian Tang, Zhihao Zheng},pdfsubject={Mathematics},pdfkeywords={Boolean functions, Fourier gaps, total influence, exact moments}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\ifdefined\pdfinterwordspaceon\pdfinterwordspaceon\fi

\allowdisplaybreaks[1]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\numberwithin{equation}{section}

\title[Fourier gaps of monotone Boolean functions]{Fourier gaps and exact low-degree projections of monotone Boolean functions}
\author[Y. Peng]{Yibo Peng\textsuperscript{1}}
\author[H. Tang]{Haotian Tang\textsuperscript{1}}
\author[Z. Zheng]{Zhihao Zheng\textsuperscript{2}}
\makeatletter
\renewcommand{\@setauthors}{%
  \begingroup
    \centering\author@andify\authors
    \vskip 12pt
    {\normalsize\scshape\authors\par}
    \vskip 5pt
    {\footnotesize
      \textsuperscript{1}\,School of Mathematical Sciences, Beijing Normal University, Beijing, China\par
      \textsuperscript{2}\,School of Physics and Astronomy, Beijing Normal University, Beijing, China\par}
    \vskip 6pt
  \endgroup}
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  \z@{.78\linespacing\@plus.25\linespacing\@minus.12\linespacing}%
  {.28\linespacing}{\normalfont\normalsize\bfseries\raggedright}}
\makeatother

\date{}
\newcommand{\R}{\mathbb R}

\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\Rea}{\operatorname{Re}}

\begin{document}
\begin{abstract}
The maximum length \(d(n)\) of an exact Fourier gap on levels \(2,\ldots,d(n)\) of an \(n\)-variable monotone Boolean function depending on every variable is \(\Theta(n^{1/3})\), with \(\limsup_{n\to\infty}d(n)/n^{1/3}\le2^{-1/3}\). We construct balanced equal-influence examples, establish the necessary influence range \(d+\log n\lesssim J\lesssim\sqrt{n/d}\) and matching logarithmic counts in its feasible interior, and prove a local exact realization theorem for perturbed low-degree projections satisfying the integer moment constraints.
\end{abstract}
\maketitle

\section{Introduction}
In the Simons Institute problem list \cite{wimmer}, Karl Wimmer asks for the growth of the maximal number of Fourier levels above level one which can vanish in a monotone Boolean function depending on every input coordinate. We prove a cubic-root law rather than merely a bound in terms of the total influence or an approximation to a gap. The problem is distinct from approximate resilience, studied by Dachman-Soled, Feldman, Tan, Wan and Wimmer \cite{resilience}, where a nearby function may be used to obtain low-degree annihilation. Here the original monotone Boolean function has the exact prescribed Fourier coefficients.

The upper estimate combines tests against squares of low-degree polynomials with the influence identity after restricting one coordinate of maximal influence. The lower estimate first corrects a symmetric fractional response in a central layer band, and then uses a random monotone construction with a free antichain. Random monotone DNF constructions and the underlying Walsh hypercontractivity and influence inequalities are established ideas \cite{resilience,odonnell,bonami,beckner}. Their approximate low-degree properties alone do not give exact moment matching for the original monotone function. We use three additional ingredients: increasing layer thresholds creating a free antichain \(A\) of independently adjustable points; a uniform low-degree error estimate over all directions simultaneously; and a deterministic integer correction on a reserved antichain \(P_0\). These operations realize exact low-order moments, not just small errors. The count of distinct realizations is then matched by a monotonicity-based entropy estimate. No claim is made about the optimal leading constant, the exact finite-dimensional extremum, or symmetry under a transitive coordinate permutation group.

\section{Notation and results}
Work on the uniform Boolean cube \(\{0,1\}^n\). Write
\(\sigma_i=2x_i-1\), \(r=|x|=\sum_i x_i\), and \(\chi_S=\prod_{i\in S}\sigma_i\). The Walsh characters are orthonormal, and \(\Pi_d\) is orthogonal projection onto their span for \(|S|\le d\); norms and expectations use the uniform probability measure. Monotone means nondecreasing in each coordinate. For \(f\) with values \(0,1\), let \(F=2f-1\); nonempty coefficient gaps are equivalent in the two conventions. We write
\[
a_i=\widehat F(\{i\})=\Pr(f(x)\ne f(x^{\oplus i})),\qquad I(f)=\sum_i a_i=J
\]
for influences, using monotonicity for the indicated equality. Indeed \(D_iF=(F_{i=1}-F_{i=0})/2\) is an indicator on the other coordinates, and
\[
\mathbb E D_iF=\mathbb E F\sigma_i,\qquad
\mathbb E(D_iF)^2=\sum_{S\ni i}\widehat F(S)^2.
\]
Thus \(a_i>0\) exactly when \(f\) depends on the \(i\)-th coordinate. For \(n\ge2\) a monotone Boolean function with all variables relevant cannot be purely affine: the sums of strictly positive first coefficients at the all-negative vertex, after flipping just one coordinate, and at the all-positive vertex are three distinct values. Hence the maximal gap \(d(n)\) is finite for such \(n\).

\begin{theorem}\label{th:gap}
Let \(d(n)\) be the largest \(d\) such that there is a monotone Boolean function depending on every variable with all Walsh coefficients at levels \(2,\ldots,d\) zero. Then
\[
d(n)\asymp n^{1/3},\qquad \limsup_{n\to\infty}d(n)n^{-1/3}\le 2^{-1/3}.
\]
For all sufficiently large \(n\), the lower bound can be realized by a balanced function with all \(n\) influences equal.
\end{theorem}
We will prove a stronger statement. Throughout, logarithms in cardinal counts and analytic estimates are natural; changing their base only changes absolute constants.
\begin{theorem}\label{th:realize}
There exist absolute constants \(c>0,C<\infty\) and \(n_0\in\N\) such that for every \(n\ge n_0\), integer \(d\ge2\), \(1/3\le b\le2/3\), and \(J>0\) satisfying
\begin{equation}\label{eq:range}
C(d+\log n)\le J,\qquad Cd\le n/J^2,
\end{equation}
put \(s=J/n\) and \(L(x)=b+s(r-n/2)\). If \(Q:\{0,1\}^n\to\R\) is any real polynomial of degree at most \(d\), not necessarily monotone or symmetric, with
\begin{equation}\label{eq:pert}
\norm{Q-L}_2\le c s^{3/2}3^{-d},\qquad
\sum_x Q(x)\prod_{i\in S}x_i\in\Z\quad(|S|\le d),
\end{equation}
there exist at least \(\exp(cs2^n)\) distinct monotone Boolean functions \(f:\{0,1\}^n\to\{0,1\}\) with \(\Pi_d f=Q\). The integer conditions are necessary for any Boolean realization.
\end{theorem}
\begin{theorem}\label{th:counts}
Every balanced monotone Boolean function with equal positive influences and vanishing levels \(2,\ldots,d\) satisfies
\[
c_1(d+\log n)\le J\le C_1\sqrt{n/d}.
\]
Conversely under \eqref{eq:range} and the integer conditions for \(Q=L\) with \(b=1/2\), such functions exist with total influence exactly \(J\); their number \(\mathcal N\) satisfies
\[
\log\mathcal N\asymp (J/n)2^n .
\]
\end{theorem}
The existence ranges need not include the endpoints with their optimal constants; the integer conditions are explicitly part of the sufficient statement.

\section{An upper estimate by positive squares}
We state a lemma for bounded real responses that does not require monotonicity.
\begin{lemma}\label{lem:squares}
Suppose \(|g|\le1\) on \(N\) fair sign variables and \(\Pi_{2m}g=b+\sum_{i=1}^N a_i\sigma_i\), where \(a_1\ge\cdots\ge a_N>0\) and \(1\le m\le N\). Put \(\epsilon=1-|b|\). Then
\begin{align}
\sum_{i=m}^N a_i^2&\le\epsilon^2/m,\label{eq:squaretail}\\
\sum_{i=1}^N a_i&\le
\frac{\epsilon N(h+1)}{2h\sqrt{(m-h+1)(N-m+1)}}
\quad(1\le h\le m).\label{eq:sum}
\end{align}
\end{lemma}
\begin{proof}
Replacing \(g(\sigma)\) by \(-g(-\sigma)\) if needed, assume \(b\ge0\). For any real polynomial \(P\) of degree at most \(m\), its square belongs to the degree-\(2m\) space after using \(\sigma_i^2=1\). Since \(g\le1\), the moment identity gives
\begin{equation}\label{eq:sqtest}
\mathbb E P^2\sum_i a_i\sigma_i\le\epsilon\mathbb E P^2.
\end{equation}
With the empty-product convention \(a_\varnothing=1\) (so \(Z_0=1,H_0=1\)), put \(a_S=\prod_{i\in S}a_i\), \(Z_t=\sum_{|S|=t}a_S^2\), and \(H_t=Z_t^{-1/2}\sum_{|S|=t}a_S\chi_S\). Walsh orthogonality gives \(\mathbb E H_t^2=1\) and orthogonality at distinct levels. Thus \(P=(H_{m-1}+H_m)/\sqrt2\) satisfies \(\mathbb E P^2=1\). The same-level terms have zero expectation against \(\sigma_i\) because multiplication by one character changes degree by one. The two adjacent-level terms combine to yield
\(\epsilon\ge m\sqrt{Z_m/Z_{m-1}}\): each \(m\)-set can be obtained from \(m\) smaller sets by adding a coordinate, and its product of weights including that coordinate is \(a_S^2\). Moreover
\[
mZ_m=\sum_{|T|=m-1}a_T^2\sum_{i\notin T}a_i^2
\ge Z_{m-1}\sum_{i=m}^Na_i^2,
\]
since \(a_1\ge\cdots\ge a_N>0\) and deleting any \(m-1\) coefficients leaves sum of squares at least that of the smallest \(N-m+1\). These two inequalities imply \eqref{eq:squaretail}.

To estimate the total, take the symmetric orthonormal functions \(e_t=\binom Nt^{-1/2}\sum_{|S|=t}\chi_S\) and \(P=(h+1)^{-1/2}\sum_{t=m-h}^me_t\). The adjacent-level coefficient is
\(\mathbb E\sigma_i e_t e_{t+1}=\binom{N-1}{t}/\sqrt{\binom Nt\binom N{t+1}}=\sqrt{(t+1)(N-t)}/N\).
For \(m-h\le t\le m-1\), this is at least \(\sqrt{(m-h+1)(N-m+1)}/N\). Count both possible orders in the cross terms of \(P^2\) to see that \eqref{eq:sqtest} implies \eqref{eq:sum}.
\end{proof}
The square test also works if the first coefficients are signed, by independently flipping the corresponding variables; zero coefficients may be handled by omitting them. In particular it bounds their absolute sum on an affine low-degree projection of any bounded response.

Now let \(F\) be a monotone sign-valued function with gap \(2,\ldots,d\) and all \(a_i>0\). Assume \(d\ge5\); bounded \(d\le4\) does not affect the asymptotic upper bound. Flip all signs and output as above if necessary to ensure \(b=\mathbb EF\ge0\). Relabel to order \(a_i\) decreasing. Restrict the first variable to \(+1\). The degree at most \(d-1\) projection on the other variables is \(b+a_1+\sum_{i>1}a_i\sigma_i\), since any original character of degree at least \(d+1\) loses at most one degree, and all levels \(2,\ldots,d\) vanish. Put \(\epsilon=1-b-a_1>0\); otherwise this restriction would have mean one and be constant, contradicting positive remaining first coefficients. With \(m=\lfloor(d-1)/2\rfloor\ge2,N=n-1\), Lemma~\ref{lem:squares} on the restriction gives \(\sum_{i>m}a_i^2\le\epsilon^2/m\). Next, condition all of the first \(m\) coordinates to be positive; its mean is \(b+\sum_{i\le m}a_i\le1\) since fixing at most \(d\) coordinates annihilates all original higher-degree terms in the conditional mean. Thus, by the decreasing order and \(b+a_1+\epsilon=1\), \(\sum_{2\le i\le m}a_i^2\le a_1\sum_{2\le i\le m}a_i\le a_1\epsilon\). The higher-level mass \(V=\sum_{|S|\ge d+1}\widehat F(S)^2\) obeys
\begin{align*}
V&=1-b^2-\sum_i a_i^2\\
&\ge 1-b^2-a_1^2-a_1\epsilon-\epsilon^2/m
=\epsilon(1+b)+2ba_1-\epsilon^2/m
\ge\epsilon(1-1/m).
\end{align*}
For each of its frequencies at least \(d\) coordinates are different from the first one. The influence identities give
\[
d\epsilon(1-1/m)\le dV\le\sum_{i>1}a_i
\le\frac{\epsilon N(h+1)}{2h\sqrt{(m-h+1)(N-m+1)}} .
\]
Here \(1-1/m\ge1/2>0\). Cancel the same strictly positive \(\epsilon\) on both sides. Along any sequence with unbounded \(d\) choose \(h=\lfloor\sqrt m\rfloor\); since \(m\le N/2\) up to rounding, this first gives \(d=O(n^{1/3})\). Substituting that coarse bound back shows \(N\sim n\), \(N-m+1\sim n\), \(m-h+1\sim d/2\), \((h+1)/h\to1\), and \(1-1/m\to1\). We therefore get \(d\le (1+o(1))\sqrt{n/(2d)}\), giving the limsup in Theorem~\ref{th:gap}. Bounded subsequences of \(d\) do not affect it. This is uniform over bias and distance to dictatorship, precisely because the two sides used the same \(\epsilon\).

\section{A legal fractional response in a central band}
We will use the classical degree-\(d\) Bonami--Beckner fourth-moment inequality \cite{bonami,beckner,odonnell}
\begin{equation}\label{eq:hyper}
\norm P_4^2\le3^d\norm P_2^2 \quad(\deg P\le d).
\end{equation}
For clarity it follows by iterating the two-point calculation
\(\big((A+B)^4+(A-B)^4\big)/2=A^4+6A^2B^2+B^4\le(A^2+3B^2)^2\).
For a polynomial in independent signs split off its last sign, take the square root of the averaged fourth power, and apply Minkowski for the two remaining squared functions. This bounds \(\norm P_4^2\) by the sum of \(\norm A_4^2+3\norm B_4^2\). Iterating in all variables weights each squared Walsh coefficient by \(3^{|S|}\), giving \eqref{eq:hyper}.

Let \(T=n/J^2\), \(s=J/n\), and
\[
B=\{|r-n/2|\le n/(16J)\}.
\]
Under \eqref{eq:range}, \(T\ge Cd\). We prove existence of a symmetric \(g\), taking values in \([0,1]\), with
\begin{equation}\label{eq:band}
\begin{gathered}\Pi_d g=L,\quad g=0\text{ below }B,\quad g=1\text{ above }B,\\ \tfrac14\le g(r)\le\tfrac34,\qquad 0.9s\le g(r+1)-g(r)\le1.1s\ \ (r,r+1\in B).\end{gathered}
\end{equation}
Start with \(g_0=L\) on \(B\), and zero and one outside according to side. Hoeffding's inequality gives \(\Pr(B^c)\le2\exp(-2(n/(16J))^2/n)=2e^{-T/128}\). Since \(r-n/2=\frac12\sum_i\sigma_i\), independence gives \(\mathbb E(r-n/2)^4=(n+3n(n-1))/16\le3n^2/16\). The identity \(s\sqrt n=1/\sqrt T\le1\) gives \(\norm L_4=O(1)\). The difference \(L-g_0\) is supported on \(B^c\) with \(\norm{L-g_0}_4=O(1)\), so by Cauchy--Schwarz,
\[
\norm{L-g_0}_2\le\norm{L-g_0}_4\,\Pr(B^c)^{1/4}\le C_0e^{-T/512}.
\] On the symmetric degree-\(d\) polynomial subspace let \(GP=\Pi_d(1_BP)\). It is self-adjoint, and
\[
0\le\langle(I-G)P,P\rangle
\le\Pr(B^c)^{1/2}\norm P_4^2
\le\sqrt2 e^{-T/256}3^d\norm P_2^2 .
\]
For a sufficiently large absolute \(C\) in \(T\ge Cd\) the operator norm of \(I-G\) is at most \(1/2\). Thus the self-adjoint \(G\) has spectrum in \([1/2,1]\) on the symmetric polynomial subspace, so it is invertible and \(\norm{G^{-1}}\le2\). Choose \(P=G^{-1}\Pi_d(L-g_0)\) and \(g=g_0+1_BP\). The projection of a symmetric function is symmetric because the degree projector commutes with coordinate permutations. Hence this equation matches the entire degree-\(d\) projection, not only selected symmetric tests. Also \(\norm P_2\le 2C_0 e^{-T/512}\).

We need pointwise and difference estimates that retain the small slope \(s\). The symmetric Walsh sums \(e_j\) on \(n\) variables are orthonormal and their generating polynomial is
\[
\binom nj^{1/2}e_j(r)=[z^j](1+z)^r(1-z)^{n-r}.
\]
For \(1\le j\le d\) use Cauchy's coefficient formula on \(|z|=\sqrt{j/n}\), at most \(1/2\) for large enough \(C\) since \(d\le n/C\). With \(F_r(z)=(1+z)^r(1-z)^{n-r}\), expand
\[
\log|F_r(z)|=(2r-n)\Rea z+O(n|z|^2)
\le2|r-n/2|\sqrt{j/n}+C_1j.
\]
Here \(n|z|^2=j\) and \(|\Rea z|\le|z|\). The generating polynomial itself changes by \((1+z)/(1-z)\); its first difference is
\[
F_{r+1}(z)-F_r(z)=\left(\frac{1+z}{1-z}-1\right)F_r(z)=\frac{2z}{1-z}F_r(z).
\]
The difference multiplier has modulus at most \(4\sqrt{j/n}\) on this circle. The Cauchy factor \((n/j)^{j/2}\) is canceled by \(\binom nj^{1/2}\ge(n/j)^{j/2}\). Hence on the central band
\[
|e_j(r)|+\sqrt{n/j}|\Delta e_j(r)|\le C_2 e^{C_2j+C_2\sqrt{Tj}} .
\]
The zero-degree function is constant. Expand \(P=\sum_{j\le d}c_j e_j\), use Cauchy--Schwarz and the norm estimate, and bound the polynomial factors in \(d\) by \(C_3(d+1)\). This gives
\[
\sup_B|P|+\sqrt n\sup_{r,r+1\in B}|\Delta P(r)|
\le C_3(d+1)e^{C_3 d+C_3\sqrt{Td}-T/512}
\le e^{-T/1024}
\]
by increasing the absolute \(C\). This last bound is less than \(1/100\) and \(1/(10\sqrt T)\) for sufficiently large \(C\). On \(B\), \(|L-b|\le1/16\), so even at the extreme permitted means \(b=1/3,2/3\) the corrected values lie in \([1/4,3/4]\). Since \(s=1/\sqrt{nT}\), the derivative-error bound is at most \(s/10\), proving \eqref{eq:band}. The jumps at either edge of \(B\) are monotone by the values in this interval. This construction needs \(T\) only proportional to \(d\), not proportional to \(\log n\).

\section{A random partial Boolean table and its free antichain}
Throughout this section retain \eqref{eq:range} and \(g\) from \eqref{eq:band}. Put \(K=\lfloor J/16\rfloor\) and assign independent mean-one exponential random variables \(Z_D\) to all \(K\)-subsets \(D\) of coordinates. For \(x\), viewed as the set of its positive coordinates, let \(Y_x=\min_{D\subset x,\,|D|=K}Z_D\), with infinity if no \(D\) qualifies. The quantity \(Y_x\) is nonincreasing as \(x\) increases.

For each band layer \(r\), write \(M_r=\binom rK\), \(h_r=-\log(1-g(r))\), \(z_r=h_r/M_r\).
Since \(r=n/2+o(n)\), \(K\le J/16=o(n)\), and \eqref{eq:band} holds, the mean-value estimate for \(-\log(1-v)\) and the binomial ratio give
\[
1.2s\le h_{r+1}-h_r\le4.4s,\qquad
M_{r+1}/M_r-1=K/(r+1-K)\le s/4.
\]
The derivative of \(-\log(1-v)\) lies between \(4/3\) and \(4\) on the stated interval. Since \(1.2-(\log4)/4>0\) and \(h_r\le\log4\), we infer \(M_r(z_{r+1}-z_r)\asymp s\) with positive lower constant, since this is \((h_{r+1}-h_r-h_r(M_{r+1}/M_r-1))/(M_{r+1}/M_r)\). Choose boundaries \(\lambda_r=(z_r+z_{r+1})/2\) between adjacent layers. If \(r_-,r_+\) are the extreme band layers, add
\(\lambda_{r_--1}=z_{r_-}-s/(4M_{r_-})\) and
\(\lambda_{r_+}=z_{r_+}+s/(4M_{r_+})\).
All these thresholds are increasing; the first is nonnegative as \(h_{r_-}\ge-\log(3/4)\) and \(s\to0\).

For a point of layer \(r\) in \(B\), fix the value one if \(Y_x\le\lambda_{r-1}\), fix zero if \(Y_x>\lambda_r\), and otherwise declare it free. Outside the band use \(g=0\) or \(1\). For a free or fixed-one point, every strict superset is fixed one (its threshold for one is at least \(\lambda_r\) while its \(Y\) is at most \(Y_x\)); similarly every strict subset of a free point is fixed zero, because its zero-threshold is at most \(\lambda_{r-1}\) while its \(Y\) is at least \(Y_x>\lambda_{r-1}\). This gives monotonicity for the fixed points and makes the free points \(A\) an antichain on which arbitrary fillings in \([0,1]\) preserve monotonicity.
Since \(Y_x\) has exponential rate \(M_r\), the probability of freedom is
\(p_r=e^{-M_r\lambda_{r-1}}-e^{-M_r\lambda_r}\asymp s\).
Fill the free points at the fractional value
\[
t_r=(e^{-M_r\lambda_{r-1}}-e^{-h_r})/p_r.
\]
The distances \(|M_r\lambda_{r-1}-h_r|\) and \(|M_r\lambda_r-h_r|\) are both comparable to \(s\), so \(c_0\le t_r\le1-c_0\) for an absolute \(c_0>0\). The resulting random table \(H\) has \(\mathbb E_Z H(x)=1-e^{-h_r}=g(r)\) on each band layer, and identically equals \(g\) outside.

\subsection{A simultaneous low-degree error estimate}
We need one realization which approximates all directions at once. For \(V=H\) or \(1_A\), take \(V_0=V-\mathbb E_ZV\). Let \(x,y\) be a pair of uniform inputs with correlation \(1/2\) between each corresponding sign, independently across coordinates. Expanding in Walsh characters, the noise inner product is
\[
\mathbb E_{x,y}\operatorname{Cov}_Z(V(x),V(y))
=\sum_S2^{-|S|}\mathbb E_Z|\widehat V_0(S)|^2
\ge 2^{-2d}\mathbb E_Z\norm{\Pi_{2d}V_0}_2^2.
\]
Here cross-level expectations vanish by coordinate independence and fairness, while a common character contributes \((1/2)^{|S|}\).

If either input is outside the band its covariance is zero. Otherwise couple a second \(V(y)\) by replacing every common label \(Z_D\), \(D\subset x\cap y\), with an independent copy for \(y\). Denote this copy by \(\widetilde V(y)\); it is independent of \(V(x)\) and identically distributed with \(V(y)\). Since \(V\in[0,1]\),
\[
|\operatorname{Cov}_Z(V(x),V(y))|
=\left|\mathbb E_Z[(V(x)-\mathbb E_Z V(x))(V(y)-\widetilde V(y))]\right|
\le\Pr_Z(V(y)\ne\widetilde V(y)).
\]
A difference requires some common label or its replacement to be at most \(\lambda_{|y|}\). The union bound gives probability at most \(2\binom{|x\cap y|}K(1-e^{-\lambda_{|y|}})\le2\binom{|x\cap y|}K\lambda_{|y|}\). Since \(M_r z_r=h_r\le\log4\) and \(M_r\lambda_r\le\log4+O(s)\), including the endpoint convention, we obtain
\[
|\operatorname{Cov}_Z(V(x),V(y))|
\le \min\left(1,\ C\frac{\binom{|x\cap y|}K}{\binom{|y|}K}\right).
\]
The overlap \(|x\cap y|\) has the \(\operatorname{Bin}(n,3/8)\) distribution, so the event above \(7n/16\) has probability \(e^{-\Omega(n)}\). On its complement \(J\ge C\log n\) implies \(1/(16J)<0.01\) uniformly for sufficiently large \(n\), so \(|y|\ge0.49n\). The product formula gives (with zero if \(|x\cap y|<K\))
\[
\frac{\binom{|x\cap y|}K}{\binom{|y|}K}
\le (|x\cap y|/|y|)^K\le (7/(16\cdot0.49))^K=(25/28)^K.
\] It follows that the sum of expected squared degree-\(2d\) errors for the two random tables is at most \(C4^d e^{-c_2K}\).

Set \(R_*=s^{3/2}3^{-d}\). For each sufficiently large fixed absolute \(C\) in \eqref{eq:range}, \(K\ge c_3 C(d+\log n)\), which makes \(2^de^{-c_2K/2}=o(R_*)\), since \(s\ge n^{-1}\). Selecting one realization with the combined squared error at most its expected value gives
\begin{equation}\label{eq:err}
\norm{\Pi_{2d}(H-g)}_2+\norm{\Pi_{2d}(1_A-\mathbb E_Z1_A)}_2=o(R_*).
\end{equation}
For any degree-\(d\) polynomial \(P\), by \eqref{eq:hyper},
\[
\mathbb E1_A P^2\ge c_4s\,\mathbb E1_B P^2
-o(R_*)\norm{P^2}_2
\ge c_5s\norm P_2^2.
\]
Here \(\mathbb E_Z1_A=p_r\asymp s\) on \(B\), \(\norm{P^2}_2=\norm P_4^2\le3^d\norm P_2^2\); the same Hoeffding and hypercontractive estimate used for the operator \(G\) shows \(\mathbb E1_B P^2\ge\frac12\norm P_2^2\), also for nonsymmetric \(P\). Finally \(o(R_*)3^d=o(s^{3/2})=o(s)\).

These conclusions persist if we pre-reserve any antichain \(P_0\) and preassign arbitrary Boolean values there, fixing its strict lower and upper sets to zero and one respectively, provided the entire comparable region has measure \(e^{-c_*n}\) or less for a fixed \(c_*>0\). Overwrite the random partial table on this region. Monotonicity remains valid: the modified upper set is upward-closed, the lower set downward-closed, and surviving free points are incomparable with \(P_0\). The free antichain loses only points in the prescribed region. The \(L^2\) norm changes of the table and the free indicator are each at most \(e^{-c_*n/2}\), which is \(o(R_*)\) because \eqref{eq:range} gives \(d=O(n^{1/3})\) and \(s\ge1/n\). Thus the foregoing error and quadratic estimates still hold.
\subsection{Separating discrete choices from fractional correction}
Split the surviving \(A\) at random, independently with probability \(1/2\), into \(A_1,A_2\). Let \(M_t=\sum_{j\le t}\binom nj\) denote the degree-\(t\) dimension. Because all normalized Walsh characters have modulus one, independence gives
\[
\mathbb E_{\rm split}\norm{\Pi_{2d}(1_{A_2}-1_A/2)}_2^2
\le 2^{-n}M_{2d}=e^{-\Omega(n)} .
\]
For each coefficient, \(2^{-n}\sum_{x\in A}\xi_x\chi_S(x)\) with \(\xi_x=\pm1/2\) independent centered, the variance equals \(2^{-2n}|A|/4\le2^{-n}\). Sum over coefficients. The final exponential bound follows from \(d=O(n^{1/3})\), for which \(\log M_{2d}=O(d\log n)=o(n)\). Choose a split with this small error. Applying \eqref{eq:hyper} to any low-degree \(P\), the preceding quadratic estimate for \(A\) implies
\begin{equation}\label{eq:split}
\mathbb E1_{A_i}P^2\ge c_6 s\norm P_2^2\quad(i=1,2)
\end{equation}
after reducing the constant; the projection error times \(3^d\) is exponentially small. Taking \(P=1\) gives \(|A_i|\ge c_6s2^n\).

On \(A_1\), independently round each \(t_x\in[c_0,1-c_0]\) to one with probability \(t_x\), zero otherwise. For the resulting increment, the expected squared norm of its degree-\(d\) projection is at most \(2^{-n}M_d\) by the same variance calculation, since a Bernoulli increment centered by \(t_x\) has variance \(t_x(1-t_x)\le1/4\). Thus an event of probability at least \(1/2\) consists of choices with exponentially small projection error (twice the expected squared norm suffices), while every individual assignment has probability at most \((1-c_0)^{|A_1|}\). Consequently there are at least \(\exp(c_7s2^n)\) distinct assignments of this kind for some absolute \(c_7>0\).

For any such assignment, allow the values on \(A_2\) to vary by at most \(c_0\) from \(t_x\), keeping them in \([0,1]\); these changes all preserve monotonicity. Their degree-\(d\) projections form a centrally symmetric compact convex set. Its support in direction \(P\) of degree at most \(d\) and \(\norm P_2=1\) is \(c_0\mathbb E1_{A_2}|P|\). Interpolation \(\norm{1_{A_2}P}_2\le\norm{1_{A_2}P}_1^{1/3}\norm{1_{A_2}P}_4^{2/3}\) gives
\[
c_0\mathbb E1_{A_2}|P|
\ge c_0\frac{(\mathbb E1_{A_2}P^2)^{3/2}}{\norm P_4^2}
\ge c_8s^{3/2}3^{-d}=c_8 R_* ,
\]
by \eqref{eq:split} and \eqref{eq:hyper}. The finite-dimensional separation theorem implies that this compact symmetric convex set contains the \(L^2\) ball of radius \(c_8R_*\): if \(u\) in that ball lay outside, a separating unit direction \(P\) would give \(c_8R_*\ge\langle P,u\rangle>c_0\mathbb E1_{A_2}|P|\ge c_8R_*\), a contradiction. The combined prior errors \eqref{eq:err}, the reserve modifications and the discrete choices are \(o(R_*)\). Thus for \(\norm{Q-L}_2\le cR_*\), with \(c<c_8/2\), we can move the \(A_2\) values to achieve exact fractional projection \(Q\), for each of the distinct already fixed assignments on \(A_1\). The remaining problem is to round the fractional \(A_2\) values without changing any of these choices or the requested projection.

\section{Exact integer correction on a reserved antichain}
Use \(0,1\) coordinates, and unnormalized monomial moments
\[
L_S(f)=\sum_{x\in\{0,1\}^n}f(x)\prod_{i\in S}x_i,\qquad |S|\le d.
\]
The empty moment is the sum of all values, and the monomials span exactly the Walsh low-degree subspace by \(\sigma_i=2x_i-1\). These moments are integers for Boolean functions. We prove a deterministic rounding lemma to be combined with the preceding fractional construction.
\begin{lemma}\label{lem:integer}
Assume \(d^2\log(n+1)=o(n)\), \(d\ge1\). There is a prescribed antichain \(P_0\) with prescribed initial Boolean values on it, whose comparable region (strict above, strict below, and itself) has measure \(2^{-n/2+o(n)}\). Let any monotone fractional function have these prescribed values, with its strict upper region fixed one and lower region fixed zero; let all other fractional values belong to a free antichain \(A\) incomparable with \(P_0\), on which any \([0,1]\) assignment remains allowed. If its moments \(L_S(f)\), \(|S|\le d\), are integers, one can turn it Boolean by modifying only \(A\cup P_0\) while preserving every such moment.
\end{lemma}
\begin{proof}
We first build a local operation for a chosen monomial \(S\), \(|S|=k\ge1\). For each \(i\in S\), select distinct auxiliary coordinates \(u_i,v_i\), disjoint from \(S\) and from all other such pairs. On the triple \(i,u_i,v_i\) define two differences of binary patterns,
\[
p_i=110-001=e_i+e_{u_i}-e_{v_i},\qquad
q_i=010-001=e_{u_i}-e_{v_i}.
\]
In each difference the two binary patterns are incomparable, and as vectors \(p_i-q_i=e_i\). Expand the product of these \(k\) differences, selecting \(p_i\) or \(q_i\) independently. For each of the \(2^k\) direction choices prepare a separate set of \(2^k\) vertices, obtained by independently selecting the positive or negative pattern in each of the \(k\) triples, with outside coordinates fixed for that set. These \(2^k\) vertices in a set are mutually incomparable: for any distinct pair, their differing triple has incomparable patterns. The signed weight on a vertex is the expansion sign of the direction choice times the product of signs of its selected patterns. Preset value zero on positive vertices and one on negative vertices, then reverse them to implement the corresponding signed changes in the moments; the opposite preset implements the opposite change.

To determine a moment of degree at most \(k\), if its monomial misses a triple, the sum cancels between the two choices in that triple, since the monomial is unchanged and all outside coordinates fixed within that set. If it meets every triple, it must include exactly one coordinate in each and none outside because its degree is at most \(k\). Its signed sum over all choices in each set is the product of those coordinates of the selected difference; summing with the expansion signs over direction choices gives the product of the corresponding entries of \(p_i-q_i=e_i\). Thus the only changed moment of degree at most \(k\) is \(L_S\), and its change is \(+1\). All higher moments change by at most \(4^k\) in absolute value since that is the number of unit changes. Different direction choices may use different fixed outside coordinates: a monomial meeting all triples has no outside coordinate to detect them, while a monomial missing a triple cancels within each set separately. For \(k=0\), one reserved point implements a unit change of the empty moment.

We now preallocate enough independent operations for all moments. Let
\[
M=\sum_{k=0}^d\binom nk,\qquad
B_k=M\prod_{h=0}^{k-1}\big(1+4^h\binom nh\big).
\]
For each degree-\(k\) monomial, prepare \(B_k\) operations of each sign. Each operation requires \(2^k\) sets of \(2^k\) vertices; the total number of both sets and vertices is bounded by \(\exp(O(d^2\log(n+1)))=e^{o(n)}\). Indeed \(\log M=O(d\log(n+1))\), and summing \(\log(1+4^h\binom nh)\lesssim1+h\log(n+1)\) over \(h<d\) gives the required order.

To keep all sets mutually incomparable, pair consecutive coordinates in the full cube, and if \(n\) is odd set the leftover to zero. Associate each set a codeword of length \(\lfloor n/2\rfloor\) whose entries prescribe either \(10\) or \(01\) on the corresponding pair. Choose the codewords pairwise at Hamming distance greater than \(6d\). Greedy selection suffices: each selection excludes at most \(\sum_{j\le6d}\binom{\lfloor n/2\rfloor}j=e^{o(n)}\) words, while the full code space has \(2^{\lfloor n/2\rfloor}\) words and only \(e^{o(n)}\) selections are needed. The required number times maximum excluded ball size is \(e^{o(n)}=o(2^{\lfloor n/2\rfloor})\), so greedy selection succeeds. Within each set override just its \(3k\le3d\) coordinates with the specified triple patterns. Two distinct sets affect at most \(6d\) paired positions in total, so at least one pair where their original codewords differ is unaltered in both. On this pair the patterns are \(10,01\), proving incomparability of any two vertices from distinct sets. Hence their union \(P_0\) is an antichain, with each point of weight \(n/2+O(d+1)\). The number of vertices comparable to a point of weight \(r\) is at most \(2^r+2^{n-r}\), since subsets and supersets are counted separately. Multiplying by the number of reserved vertices and dividing by \(2^n\) gives \(2^{-n/2+o(n)}\), as claimed. All initial signs were specified before any target moments were chosen.

For the rounding, vary just the free points in \(A\) subject to their \([0,1]\) constraints and the \(M\) fixed monomial equalities. This defines a nonempty compact convex polytope in \([0,1]^{|A|}\), hence it has an extreme point (for example successively maximize each coordinate over the preceding maximizing face). At any extreme point at most \(M\) coordinates are strictly between zero and one: a larger set of fractional columns of the \(M\)-row moment matrix would have a nontrivial linear dependence, allowing a small two-sided perturbation keeping all constraints, contrary to extremality. Round the remaining fractional entries arbitrarily to zero or one, leaving at most \(M\) absolute error per moment because each of at most \(M\) fractional vertices changes by at most one and each monomial takes values in \(\{0,1\}\). The errors are integers because both the rounded table's moments and the prescribed moments are integers. Correct by increasing degree \(k=0,\ldots,d\). When entering degree \(k\), all errors are bounded by \(B_k\): this is true initially since \(B_0=M\). Use the required number of reserved operations with appropriate sign for each degree-\(k\) monomial. The operations do not affect any other moment of degree at most \(k\), so all corrected ones stay exact. They change a given higher moment by at most \(4^k\binom nk B_k\) altogether, in addition to the previous bound \(B_k\); this is \(B_{k+1}\) after addition. Induction gives enough copies at every stage. At the end all moments are exact. No reserved point set is used more than once, and the strict upper and lower neighbors of the reserve and all already fixed points outside \(A\cup P_0\) are unchanged. Incomparability therefore ensures monotonicity throughout.
\end{proof}

As a supplementary finite check of the local integer switch, the accompanying source file \texttt{switches.py} (called by \texttt{replay.py}) implements exact enumeration for \(k=0,\ldots,5\). Encoding each of the \(k\) direction choices by a two-bit marker \(10\) or \(01\) adds \(2k\) coordinates to the \(3k\) triple coordinates, giving \(5k\) coordinates. The script enumerates \(4^k\) vertices, checks pairwise incomparability and tests every monomial of degree at most \(k\); for \(k=5\) there are \(4^5=1{,}024\) vertices and \(\sum_{j=0}^5\binom{25}{j}=68{,}406\) monomials. The proof of Lemma~\ref{lem:integer} is independent of these checks; the source package contains the script and its recorded output.

\begin{proof}[Proof of Theorem~\ref{th:realize}]
The parameter conditions imply \(Cd\le n/J^2\) and \(J\ge Cd\); hence \(C^3d^3\le n\), in particular \(d^2\log(n+1)=o(n)\). Start by reserving \(P_0\) as in Lemma~\ref{lem:integer}. Construct the fractional layer profile \eqref{eq:band}, then the random partial Boolean table with this prescribed region overwritten. Its low-degree error and quadratic lower estimate hold by the exponential comparable-region bound. Split the remaining free set into \(A_1,A_2\), obtaining at least \(\exp(c_7s2^n)\) assignments on \(A_1\) that allow a fractional correction on \(A_2\) to \(\Pi_df=Q\). For each such fractional completion, the imposed moments are integers by \eqref{eq:pert}. Apply Lemma~\ref{lem:integer} with \(A=A_2\), which changes only \(A_2\cup P_0\) and keeps the prescribed low moments. These moments determine precisely \(\Pi_d\), so we obtain Boolean \(f\) with the target projection and keep the fixed choices on \(A_1\). Separate choices on \(A_1\) result in different functions. This proves the existence count after reducing the absolute constant \(c\) if necessary. Necessity of the moment integrality follows because each unnormalized monomial moment is a sum of Boolean values on a subset of the cube.
\end{proof}

\section{Gap, influence range, and entropy}
\subsection{Balanced equal-influence examples}
For the affine response \(Q=L=b+s(r-n/2)\) the unnormalized monomial of degree \(k\) has moment
\[
\sum_x L(x)\prod_{i\in S}x_i=2^{n-k}(b+sk/2).
\]
This is because the monomial restricts to inputs with the \(k\) coordinates fixed to one, whose conditional Hamming-weight mean is \(k+(n-k)/2\). Take \(b=1/2\), \(d=\lfloor c_*n^{1/3}\rfloor\) with sufficiently small \(c_*>0\), and choose \(J\in[2Cd,3Cd]\) so that \(s=J/n\) is an integer multiple of \(2^{-(n-d-1)}\). The grid spacing for \(J\) is \(n2^{-(n-d-1)}\), exponentially small, so possible for all sufficiently large \(n\). Every displayed moment is integral for \(k\le d\): \(2^{n-k}/2\) is integral, and the slope contribution is \(k\,2^{d-k}\) times an integer. The lower bound in \eqref{eq:range} holds when \(d\) dominates \(\log n\); the upper is ensured by \(9C^3c_*^3<1\). Theorem~\ref{th:realize} produces monotone Boolean \(f\) with
\[
\Pi_df=\frac12+\frac s2\sum_i\sigma_i,\qquad
\Pi_dF=s\sum_i\sigma_i.
\]
Hence \(f\) is balanced and its influences are all exactly \(s>0\). It depends on every coordinate and has all required levels zero. This establishes the lower bound of Theorem~\ref{th:gap}. More explicitly for any fixed values of at most \(d\) variables the conditional mean of \(f\) is exactly \(1/2+(s/2)\sum_{\rm fixed\,i}\sigma_i\), because integrating the unfixed variables removes every character not contained in the fixed set. After fixing at most \(d-1\) variables, fixing an additional coordinate to \(+1\) or \(-1\) gives two means whose difference is \(s\). This equals the remaining coordinate's conditional influence by monotonicity of the restricted function.

\subsection{Necessary influence bounds}
For balanced equal-influence sign-valued \(F\) with the gap, \(\Pi_d F=(J/n)\sum_i\sigma_i\). Apply Lemma~\ref{lem:squares}, \eqref{eq:sum}, with \(N=n,m=\lfloor d/2\rfloor,\epsilon=1\) and \(h\) comparable to \(m\) for \(m\ge2\) (use \(h=1\) if \(m=1\)). The denominator is comparable to \(\sqrt{dn}\) and \(N(h+1)/h=O(n)\), giving \(J\lesssim\sqrt{n/d}\). The degree-one mass is \(J^2/n\lesssim1/d\), so for sufficiently large \(d\) the higher mass is at least \(1/2\) by balance and Parseval. Each higher character has degree at least \(d+1\); summing influences yields \(J\ge(d+1)/2\). For bounded \(d\) use \(J=\sum_{S}|S|\widehat F(S)^2\ge\sum_{S\ne\varnothing}\widehat F(S)^2=1\).

The logarithmic lower bound is classical in the equal-influence balanced setting of Kahn--Kalai--Linial \cite{kkl}; here it also follows directly from \eqref{eq:hyper}. Write \(G_i=D_iF\), an indicator of mean \(J/n\) on the \((n-1)\)-dimensional cube. For \(t\ge1\),
\[
\sum_{1\le |S|\le t}\widehat F(S)^2
\le \sum_i\norm{\Pi_{t-1}G_i}_2^2
\le 3^{t-1}n(J/n)^{3/2}.
\]
For the first inequality, a coefficient of \(F\) on a set \(S\) appears in each derivative \(G_i\) for \(i\in S\), on \(S\setminus\{i\}\). For the second, if the projection is nonzero, pair \(G_i\) with its normalized degree-\((t-1)\) projection and use Hölder with \(4/3,4\) and \eqref{eq:hyper}, noting \(\norm{G_i}_{4/3}=(J/n)^{3/4}\). If \(J\le\log n\), take \(t=\lfloor\log n/(4\log3)\rfloor\), for which the right side is \(O(n^{-1/4}(\log n)^{3/2})=o(1)\). Since balance removes the zero coefficient and total mass is one, the mass above level \(t\) is \(1-o(1)\). Thus \(I(f)=J=\sum_S |S|\widehat F(S)^2\ge(t+1)(1-o(1))\gtrsim\log n\). The other case \(J>\log n\) is immediate. Combined with the degree bound this proves the necessary lower range of Theorem~\ref{th:counts}. Theorem~\ref{th:realize} with \(Q=L,b=1/2\) proves existence and the count lower bound in the stated interior whenever the exact integer constraints hold.

\subsection{An entropy upper bound}
In fact the number of all monotone Boolean functions with total influence at most \(J\) satisfies
\begin{equation}\label{eq:entropy}
\log(\#\{f\text{ monotone}:I(f)\le J\})\lesssim (J+\log n)2^n/n.
\end{equation}
Choose a function uniformly from this collection and sample each cube vertex independently with probability \(p_0=24\log n/n\) (for sufficiently large \(n\), less than one), independently of the sampled function. Given the selected set \(U\), first record the function values on \(U\). Monotonicity certifies a zero at any point below a recorded zero, and a one at any point above a recorded one. The undecided set is determined solely by the records and \(U\); its remaining values can be specified using at most its cardinality many bits.

For a deterministic function in the collection, outside weights \(r<n/4\) or \(r>3n/4\) of proportion at most \(2e^{-n/8}\) by Hoeffding, there are at least \(n/4\) neighbors usable for this inference: up-neighbors for zeros, down-neighbors for ones. If at least \(n/8\) of them have the same value as the point, the probability none of those is sampled is at most \((1-p_0)^{n/8}\le n^{-3}\). Otherwise at least \(n/8\) of these neighbors have differing value. Summing the differing-neighbor counts over all vertices gives \(I(f)2^n\), by summing for each coordinate the probability of a change and multiplying by \(2^n\). Thus the latter class of points has at most \(8J2^n/n\) vertices. Taking expectation over \(U\) and then the uniform function gives a mean undecided count at most \(C(J/n+n^{-3}+e^{-c n})2^n\). Since \(U\) is independent of the uniformly chosen function \(f\), its conditional binary entropy \(H_2(f\mid U)=H_2(f)=\log_2\#\{f\text{ monotone}:I(f)\le J\}\). The entropy chain rule bounds the record cost by \(\mathbb E|U|=p_0 2^n\) bits; the remaining entropy is bounded by the mean undecided count, so
\[
\log_2\#\{f\text{ monotone}:I(f)\le J\}
\le (p_0+C(J/n+n^{-3}+e^{-c n}))2^n.
\]
Multiplying by \(\ln 2\) converts binary entropy to the natural logarithm of \eqref{eq:entropy}. For the functions of Theorem~\ref{th:counts}, \(J\ge C\log n\) in the sufficient range, so the upper bound is \(O((J/n)2^n)\), matching the earlier count and completing the theorem.

\section{Non-symmetric low-degree data}
The exact projection theorem also permits small specified departures from a gap. For \(2\le |S|\le d\), suppose \(Q=L+\theta\chi_S\) with nonzero
\[
\theta\in 2^{-(n-d)}\Z,\qquad
|\theta|\le c s^{3/2}3^{-d}.
\]
Take the affine center \(L\) satisfying its monomial integrality. For a monomial on \(k\le d\) coordinates \(T\), its unnormalized pairing with \(\chi_S\) is zero unless \(S\subset T\), by cancellation in an unfixed sign coordinate; otherwise it equals \(2^{n-k}\) because the fixed signs are all \(+1\). Multiplying by \(\theta\) gives \(2^{d-k}(2^{n-d}\theta)\in\Z\), and \(\chi_S\) is orthogonal to the affine \(L\). Thus the correction has integer moments, and its \(L^2\) distance to \(L\) is exactly \(|\theta|\). Theorem~\ref{th:realize} gives the same exponential number of Boolean monotone realizations with that prescribed coefficient, retaining the affine mean and all individual first coefficients. For \(b=1/2\) these remain balanced and equal-influence. This does not claim that the inserted frequency layer vanishes; it demonstrates exact local moment realization even for nonsymmetric prescribed projections.

\section*{AI assistance and author responsibility}
OpenAI ChatGPT assisted with mathematical reasoning, literature examination, computational checking of finite integer-switch examples, editing and LaTeX typesetting. The authors take full responsibility for the content of this paper.


\begin{thebibliography}{99}
\bibitem{wimmer} K. Wimmer, \emph{Almost-resiliency of monotone functions}, Simons Institute problem list, p.~10, \url{https://simons.berkeley.edu/sites/default/files/openprobsmerged.pdf}.
\bibitem{resilience} D. Dachman-Soled, V. Feldman, L.-Y. Tan, A. Wan and K. Wimmer, \emph{Approximate resilience, monotonicity, and the complexity of agnostic learning}, Proc. 26th Annual ACM--SIAM Symposium on Discrete Algorithms (SODA 2015), 498--511, \href{https://doi.org/10.1137/1.9781611973730.34}{doi:10.1137/1.9781611973730.34}; arXiv:1405.5268 (2014).
\bibitem{kkl} J. Kahn, G. Kalai and N. Linial, \emph{The influence of variables on Boolean functions}, Proc. 29th Annual Symposium on Foundations of Computer Science (1988), 68--80.
\bibitem{odonnell} R. O'Donnell, \emph{Analysis of Boolean Functions}, Cambridge University Press, 2014.
\bibitem{bonami} A. Bonami, \emph{\'Etude des coefficients de Fourier des fonctions de \(L^p(G)\)}, Ann. Inst. Fourier 20 (1970), 335--402.
\bibitem{beckner} W. Beckner, \emph{Inequalities in Fourier analysis}, Ann. of Math. 102 (1975), 159--182.
\end{thebibliography}
\end{document}